\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{microtype}
\usepackage{amssymb}
\usepackage{booktabs}
\usepackage{listings}
\usepackage{tikz}
\tikzset{v/.style={circle,draw,inner sep=0pt,minimum size=5.5mm,font=\small},a/.style={-stealth},b/.style={-stealth,dashed}}
\usepackage[hidelinks,pdfusetitle]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\sm}{\setminus}
\newcommand{\In}{\operatorname{in}}

\newcommand{\AuthorName}{Anton Storm van's Gravesande}
\newcommand{\AuthorAddress}{Independent researcher, Munich, Germany}
\newcommand{\AuthorEmail}{antonstorm@mail.de}
\newcommand{\PaperDate}{26 December 2026}

\title[The largest Slater index of tournaments with up to 19 vertices]%
{The largest Slater index\\ of tournaments with up to 19 vertices}
\author{\AuthorName}
\address{\AuthorAddress}
\email{\AuthorEmail}
\date{\PaperDate}

\begin{document}

\begin{abstract}
The Slater index of a tournament is the least number of arcs whose reversal makes it transitive, that is, the size of a
minimum feedback arc set.  Let $I(n)$ be the largest Slater index of a tournament with $n$ vertices.  The values for
$n\le 13$ have been known since 1975, and the bounds $31$--$32$ for $n=14$ and $38$--$39$ for $n=15$ date from the same year.
We show that $I(14),\dots,I(19)=31,38,41,49,55,64$.  Tournaments with these indices were known; we prove that no larger index
is possible.  The vertices are split into two halves, and the arcs between them are searched exhaustively.  An inequality of
Bermond, applied to subsets of every size of one half, keeps this search short: it takes a tenth of a second for $n=14$ and
about three hours of processor time each for $n=16$ and $n=18$.  For $n\le 15$ the result has been formalized in Lean~4; for
$16\le n\le 19$ the upper bounds rest on two programs that share no code.  As consequences, Bermond's conjecture
$I(2p+1)=I(2p)+p$ of 1972, known for $p\le 6$, holds for $p\le 9$, and the known upper bounds for $20\le n\le 31$ are improved.
A doubling of quadratic residue tournaments gives examples for $14\le n\le 17$ and the new bounds $I(22)\ge 84$ and
$I(23)\ge 95$.  We also determine all tournaments with $n\le 15$ vertices and index $I(n)$.
\end{abstract}

\maketitle

\section{Introduction}

A \emph{tournament} is a directed graph with exactly one arc between any two vertices; if the arc goes from $x$ to $y$, we
say that $x$ \emph{beats}~$y$.  In a \emph{ranking} (linear order) of the vertices, an arc is \emph{backward} if the vertex
further down beats the vertex further up.  The \emph{Slater index} $i(T)$ of a tournament $T$ is the least number of
backward arcs over all rankings; a ranking that attains it is called \emph{best}.  The index is also the least number of arcs
whose reversal makes $T$ \emph{transitive}, that is, free of cycles, and the size of a minimum \emph{feedback arc set}, a set of
arcs that meets every cycle.
Slater~\cite{Slater1961} proposed it to measure the inconsistency of paired comparisons.  In optimization, finding a best
ranking is the linear ordering problem for an unweighted tournament~\cite{CharonHudry2010}; it is
NP-hard~\cite{Alon2006,CharbitThomasseYeo2007,Conitzer2006}.

How large can the index be?  Let $I(n)$ be the largest value of $i(T)$ over all tournaments with $n$ vertices, sequence
A003141 of~\cite{OEISA003141}.
This number is needed to normalize the index, for example in an ecological measure of the intransitivity of
competition~\cite{Petraitis1979,LairdSchamp2018}.
Erd\H{o}s and Moon~\cite{ErdosMoon1965} asked
for the complementary number $\binom n2-I(n)$, the largest $m$ such that every tournament with $n$ vertices has a ranking in
which at least $m$ arcs are not backward; the difference $\frac12\binom n2-I(n)$ is of order
$n^{3/2}$~\cite{Spencer1971,Spencer1980,FernandezDeLaVega1983}.  The exact values are given for $n\le 9$ by
Reid~\cite{Reid1969} and for $n=10$ and $n=11$ by Bermond~\cite{Bermond1972}, who also stated the upper bounds $22$ and
$28$ for $n=12$ and $n=13$.  Hardouin Duparc~\cite{HardouinDuparc1975} found tournaments that attain these two bounds, and
proved $31\le I(14)\le 32$ and $38\le I(15)\le 39$.  These are still the bounds in the survey by Charon and
Hudry~\cite{CharonHudry2010}.  Kotzig~\cite{Kotzig1975} studied the same number under the name \emph{maximal order
of cyclicity}, and Bermond and Kodratoff~\cite{BermondKodratoff1976} proved a lower bound that Kotzig had conjectured.

\begin{theorem}\label{main}
$I(14)=31$, $I(15)=38$, $I(16)=41$, $I(17)=49$, $I(18)=55$ and $I(19)=64$.
\end{theorem}

\begin{table}[ht]
\caption{The largest Slater index $I(n)$, and the bounds known before for $n\ge 14$.}\label{values}
\small\setlength{\tabcolsep}{4.2pt}
\begin{tabular}{@{}lccccccccccccccccccc@{}}
\toprule
$n$ & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 & 18 & 19\\
\midrule
$I(n)$ & 0 & 0 & 1 & 1 & 3 & 4 & 7 & 8 & 12 & 15 & 20 & 22 & 28 & \textbf{31} & \textbf{38} & \textbf{41} & \textbf{49} &
\textbf{55} & \textbf{64}\\
before & &&&&&&&&&&&&& 31--32 & 38--39 & 41--44 & 49--52 & 55--58 & 64--67\\
\bottomrule
\end{tabular}
\end{table}

A tournament $T$ with $n$ vertices is called \emph{extremal} if $i(T)=I(n)$.  It is \emph{regular} if every vertex beats
$(n-1)/2$ others, and \emph{nearly regular} if every vertex beats $n/2$ or $n/2-1$ others.
Bermond~\cite[p.~24]{Bermond1972} conjectured that $I(2p+1)=I(2p)+p$ for all $p$ (Conjecture~2) and noted that this
implies two further conjectures: for odd $n$ all extremal tournaments are regular (Conjecture~1), and for every $n$ some
extremal tournament is regular or nearly regular (Conjecture~3).

\begin{corollary}\label{conjecture}
Bermond's Conjectures 1, 2 and 3 hold for all $n\le 19$.
\end{corollary}

For $n\le 13$ this follows from the values known before.
A further conjecture~\cite[p.~23]{Bermond1972}, that $I(n)$ equals
the upper bounds known at that time for $12\le n\le 25$, holds only for $n=12$ and $n=13$: the bounds of Hardouin Duparc
refute it for $n=14$, $15$ and $18\le n\le 23$, those in Tables~\ref{values} and~\ref{large} for $n=16$, $17$, $24$
and~$25$.  For large $n$ the scores of the extremal tournaments are known to be close to those of a regular
one~\cite{CharonHudry2003}.

\begin{theorem}\label{extremal}
For $n=3,\dots,15$ the number of extremal tournaments with $n$ vertices up to isomorphism is
$1,\ 3,\ 1,\ 4,\ 2,\ 66,\ 8,\ 1,\ 1,\ 10,\ 2,\ 56,\ 12$.
\end{theorem}

For $n\le 11$ these numbers are due to Bermond~\cite{Bermond1972} and Hardouin Duparc~\cite{HardouinDuparc1975}; the
latter also knew two extremal tournaments with $13$ vertices.  Finally, the values of Theorem~\ref{main} lead to better
upper bounds for $20\le n\le 31$, and the construction of Section~\ref{lower} gives better lower bounds for $n=22$ and
$n=23$ (Table~\ref{large}).

\subsection*{What the results rest on}  The lower bounds are checked in less than two minutes by a short program.  The upper
bounds need three exhaustive searches, for $n=14$, $16$ and $18$.  For $n=14$, and hence for $n=15$, the whole proof
including the search has been formalized in Lean~4 (Section~\ref{lean}).  The bounds $I(16)\le 41$ and $I(18)\le 55$, on
which those for $n=17$ and $n=19$ depend, rest on two programs in different languages that share no code
and were written in separate sessions of the AI system named at the end of this paper; see Section~\ref{checks}.  Both
programs use the conditions of Section~\ref{inequality}; the second session was given the method and the results to be
confirmed, but not the first program.  Theorem~\ref{extremal} is not part of the formal proof.  Its lists for $n=8$, $10$,
$12$ and $14$ were found by both programs, and those for odd $n$ follow from them by Lemma~\ref{oddeven}(c).  The upper
bounds for $20\le n\le 31$ depend on Theorem~\ref{main} and on a short run, which was also made with two programs.  The
programs, their logs, the formal proof and the lists are available at~\cite{Repository}.

\subsection*{Earlier work on the method}  The splitting inequality used here (Lemma~\ref{split}) is a proposition
of Bermond~\cite[p.~11]{Bermond1972}, which is also, as he notes on p.~25, in the thesis of Chaty~\cite{Chaty1971}; it is
Property~5 of Hardouin Duparc~\cite{HardouinDuparc1975} and Theorem~21 in~\cite{CharonHudry2010}.  Bermond's proof of an
inequality of Jung~\cite{Jung1970} applies it to subsets of a half that consists of vertices with few defeats. Jung's
inequality gives the upper bounds $44$ and $52$ in Table~\ref{values}; Bermond and Hardouin Duparc improved it for other $n$
with one or two well-chosen subsets, the latter to $58$ and $67$ for $n=18$ and $n=19$. Hardouin Duparc also went through
cases for the two halves~\cite[pp.~38--39]{HardouinDuparc1975}: for $n=10$, to show that there is only one extremal
tournament, and for $n=14$ with both halves extremal, where the tournaments on one half and three vertices of the other were
studied exhaustively.  What we add is to search all pairs of halves by computer and to use the inequality at every stage of
the search, for subsets of every size.

The first tournaments of index $31$ and $38$ were found by Hardouin Duparc~\cite{HardouinDuparc1975}, those of index $55$
and $64$ by Bermond and Kodratoff~\cite{BermondKodratoff1976}, and those of index $41$ and $49$ by
Gunananthan~\cite{Gunananthan2026}, who published them in December 2026 together with examples for eight larger~$n$.
Our examples with $16$ and $17$ vertices are isomorphic neither to these nor to their reverses.

\section{Odd and even numbers of vertices}\label{parity}

In a nearly regular tournament $S$ with $2p$ vertices, $p$ vertices beat $p$ others and $p$ vertices beat $p-1$ others.  Let
$S^+$ be the tournament that arises from $S$ by adding a vertex that beats the former and is beaten by the latter.  It is
regular.

\begin{lemma}\label{oddeven}
Let $T$ be a tournament with $2p+1$ vertices.
\begin{enumerate}
\item[(a)] If $x$ beats $r$ vertices and is beaten by $s$, then $i(T)\le i(T-x)+\min(r,s)$.  Hence
$I(2p+1)\le I(2p)+p$.
\item[(b)] If $T$ is regular, then $i(T)=i(T-x)+p$ for every vertex~$x$.
\item[(c)] $I(2p+1)=I(2p)+p$ if and only if some extremal tournament with $2p$ vertices is nearly regular.  In this case
the extremal tournaments with $2p+1$ vertices are the tournaments $S^+$ for the nearly regular extremal tournaments $S$ with
$2p$ vertices, and deleting any vertex from them leaves such an~$S$.
\end{enumerate}
\end{lemma}

Part (a) is due to Erd\H{o}s and Moon~\cite{ErdosMoon1965}, the rest to Hardouin Duparc~\cite[Properties~2
and~3]{HardouinDuparc1975}.

\begin{proof}
(a) Put $x$ at the top or at the bottom of a best ranking of $T-x$.  Note that $\min(r,s)\le p$.

(b) In any ranking of a regular tournament the first vertex can be moved to the last place without changing the number of
backward arcs, because it beats $p$ vertices and is beaten by $p$ vertices.  So some best ranking of $T$ begins with~$x$.
It has $p$ backward arcs at $x$ and at least $i(T-x)$ others.  The other inequality is~(a).

(c) Let $S$ be extremal and nearly regular with $2p$ vertices.  By~(b), $i(S^+)=I(2p)+p$.  With (a), $I(2p+1)=I(2p)+p$, and
$S^+$ is extremal.  Conversely, suppose that this equation holds, and let $T$ be extremal with $2p+1$ vertices.  In (a) we
have $\min(r,s)\le p$ and $i(T-x)\le I(2p)$, so both are equalities, for every vertex~$x$.  Hence $T$ is regular,
$S=T-x$ is extremal and nearly regular, and $T=S^+$.
\end{proof}

By (c), Conjecture~2 for $p$ is equivalent to Conjecture~3 for $n=2p$, and it implies Conjectures 1 and~3 for $n=2p+1$.
Moreover, Theorem~\ref{main} and Corollary~\ref{conjecture} follow if we show two things for $n=14$, $16$ and $18$: some
nearly regular tournament with $n$ vertices has index $31$, $41$ and $55$, respectively (Section~\ref{lower}), and no
tournament with $n$ vertices has a larger index (Sections~\ref{inequality} and~\ref{search}).

\section{Lower bounds: a doubling construction}\label{lower}

Let $R$ be a regular tournament with $\ell$ vertices.  The tournament $D_0(R)$ has two copies $x$, $x'$ of every vertex $x$
of~$R$.  For $x$ and $y$ in $R$,
\begin{itemize}
\item $x$ beats $y$, $x$ beats $y'$, and $y'$ beats $x'$, if $x$ beats $y$ in $R$;
\item $y'$ beats $x$ if $x$ does not beat $y$ in $R$, in particular if $x=y$.
\end{itemize}
Every $x$ beats $\ell-1$ and every $x'$ beats $\ell$ vertices, so $D_0(R)$ is nearly regular.  Three more vertices $a$, $b$, $c$
are added one after the other: every $x$ beats $a$ and $b$ and is beaten by~$c$; every $x'$ is beaten by $a$ and $b$ and
beats~$c$; and $a$ beats $b$, $b$ beats $c$, and $c$ beats~$a$.  Let $D_j(R)$ be the tournament with $2\ell+j$ vertices that is
obtained in this way.  Then $D_1(R)=D_0(R)^+$ is regular, $D_2(R)$ is nearly regular, and $D_3(R)=D_2(R)^+$ is regular.
Figure~\ref{picture} shows the arcs.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.95]
\node[v] (x) at (0,1.4) {$x$}; \node[v] (y) at (2.2,1.4) {$y$};
\node[v] (X) at (0,0) {$x'$}; \node[v] (Y) at (2.2,0) {$y'$};
\draw[a] (x)--(y); \draw[a] (x)--(Y); \draw[a] (X)--(y); \draw[b] (Y)--(X); \draw[a] (X)--(x); \draw[a] (Y)--(y);
\node[v] (z) at (5.4,1.4) {$x$}; \node[v] (Z) at (5.4,0) {$x'$};
\node[v] (A) at (7.2,1.7) {$a$}; \node[v] (B) at (8.6,0.7) {$b$}; \node[v] (C) at (7.2,-0.3) {$c$};
\draw[a] (Z)--(z); \draw[a] (z)--(A); \draw[a] (z)--(B); \draw[a] (C)--(z); \draw[a] (A)--(Z); \draw[a] (B)--(Z); \draw[a] (Z)--(C);
\draw[a] (A)--(B); \draw[a] (B)--(C); \draw[a] (C)--(A);
\end{tikzpicture}
\caption{The doubling.  Left: the arcs between the copies of two vertices, if $x$ beats $y$ in $R$; the dashed arc is reversed
in the second copy.  Right: the additional vertices $a$, $b$, $c$.}\label{picture}
\end{figure}

A regular tournament is \emph{doubly regular} if the number of vertices that beat both $x$ and $y$ is the same for all pairs of
vertices $x\ne y$.  If $R$ is doubly regular, then so is $D_1(R)$; this doubling is due to Reid and
Brown~\cite{ReidBrown1972}.
Lower bounds for the Slater index of doubly regular tournaments are proved in~\cite{Satake2019,BoussairiEtAl2022}.
For a prime number $\ell\equiv 3\pmod 4$ let $Q_\ell$ be the \emph{quadratic residue
tournament} on $\Z_\ell$, in which $x$ beats $y$ if $y-x$ is a nonzero square.  It is doubly regular.  Note that
$D_1(Q_3)\cong Q_7$.

\begin{proposition}\label{examples}
The tournaments $D_j(Q_\ell)$ for $\ell=3,7,11$ have the indices in Table~\ref{doubled}.  Moreover, $i(Q_{19})=64$ and
$i(Q_{23})=92$, and deleting one vertex leaves index $55$ and~$81$.
\end{proposition}

\begin{table}[ht]
\caption{The index of the tournaments $D_j(Q_\ell)$ with $2\ell+j$ vertices.}\label{doubled}
\small
\begin{tabular}{@{}rcccc@{}}
\toprule
 & $j=0$ & $j=1$ & $j=2$ & $j=3$\\
\midrule
$\ell=3$ \ ($6$ to $9$ vertices) & 4 & 7 & 8 & 12\\
$\ell=7$ \ ($14$ to $17$ vertices) & 31 & 38 & 41 & 49\\
$\ell=11$ \ ($22$ to $25$ vertices) & 84 & 95 & 100 & 112\\
\bottomrule
\end{tabular}
\end{table}

This is a finite computation.  For a set $X$ of vertices and $y\in X$ let $\In_X(y)$ be the number of vertices of $X$ that
beat~$y$.  If $f(X)$ is the index of the subtournament on $X$, then $f(\emptyset)=0$ and
\begin{equation}\label{subsets}
f(X)=\min_{y\in X}\bigl(f(X\sm\{y\})+\In_X(y)\bigr),
\end{equation}
because a vertex $y$ at the top of a ranking of $X$ is the end of $\In_X(y)$ backward
arcs~\cite{Lawler1964,RemageThompson1966}.
With at most $2^{25}$ subsets this takes less than two minutes.  By
Lemma~\ref{oddeven}(b) the columns $j=1$ and $j=3$ also follow from the other two.  As a further check, the branch-and-bound
program that Charon and Hudry distribute~\cite{HudryProgram} returns the same indices for $14$ to $19$, $22$ and $23$ vertices.

By Theorem~\ref{main} and Table~\ref{values}, all eight tournaments in the first two rows are extremal, and for $n=3$, $7$,
$11$, $15$ and $19$ some doubly regular tournament is extremal.  In the third row, $100$ and $112$ equal the indices of the
examples of Gunananthan~\cite{Gunananthan2026} for $n=24$ and $n=25$, while $84$ and $95$ exceed the values $82$ and $93$
given there for $n=22$ and $n=23$.  We do not know whether these four tournaments are extremal.
Among the tournaments $D_j(R)$, where $R$ is any of the $1223$ regular tournaments with eleven vertices, they have the largest
index for each~$j$.  And none of the $37$ doubly regular tournaments with $23$ vertices~\cite{McKayDigraphs} has an index
above~$95$.

Charon and Hudry~\cite[Open problem~5]{CharonHudry2010} ask whether $Q_n$ is extremal for every prime $n\equiv 3\pmod 4$.
This is true for $n=3$, $7$, $11$ and $19$, but not for $n=23$, since $92<95$; the value $93$ of~\cite{Gunananthan2026} had
already shown this.

\section{The splitting inequality}\label{inequality}

For a set $X$ of vertices of $T$ let $T[X]$ be the subtournament on $X$.

\begin{lemma}[Bermond]\label{split}
Let $V$ be the vertex set of $T$, and let $X\subseteq V$ be a set of $k$ vertices each of which is beaten by at most
$h$ vertices of~$T$.  Then
\[
  i(T)\ \le\ i(T[X])+i(T[V\sm X])+hk-\tbinom k2 .
\]
\end{lemma}

\begin{proof}
Rank $X$ in a best order and then $V\sm X$ in a best order.  The backward arcs between the two parts are the arcs from
$V\sm X$ to $X$.  At most $hk$ arcs end in $X$, and $\binom k2$ of them start in~$X$.
\end{proof}

Let $n=2q$ and $h=q-1$.  Call a vertex \emph{low} if at most $h$ vertices beat it.  (It has a low number of defeats; the low
vertices will be ranked first.)  A vertex that is not low beats at most $h$ vertices, so it is low in the tournament with all
arcs reversed.  Reversal does not change the index.  Therefore we may assume that $T$ has at least $q$ low vertices.  Let $P$
be a set of $q$ low vertices and $Q$ the set of the other $q$ vertices.  Lemma~\ref{split} with $X=P\sm U$ gives the following.

\begin{proposition}\label{conditions}
If $i(T)\ge t$, then for every subset $U$ of $P$, with $k=|P\sm U|$,
\begin{equation}\label{all}
  i(T[Q\cup U])\ \ge\ \tau(U):=t-i(T[P\sm U])-hk+\tbinom k2 .
\end{equation}
In particular \textup{(}$U=\emptyset$\textup{)}, $i(T[P])+i(T[Q])\ge t-\binom q2$.
\end{proposition}

The bounds $\tau(U)$ depend on $T[P]$ only.  There are $2^q$ conditions, and the condition for $U=P$ is $i(T)\ge t$.

\begin{example}\label{small}
\emph{$I(8)\le 8$.}  Let $q=4$ and $t=9$.  By the last statement $i(T[P])+i(T[Q])\ge 3$, but $I(4)=1$.

\emph{$I(10)\le 15$.}  Let $q=5$ and $t=16$.  Now $i(T[P])+i(T[Q])\ge 6=2I(5)$, so $T[P]$ is the only tournament with
five vertices and index~$3$, the regular one.  Deleting a vertex $x$ leaves index $1$.  For $U=\{x\}$ condition
(\ref{all}) says $i(T[Q\cup\{x\}])\ge 16-1-16+6=5$, but $I(6)=4$.

\emph{$I(12)\le 22$, first step.}  Let $q=6$ and $t=23$.  Both halves must have index $4=I(6)$, which leaves $4\cdot 4$ pairs.
If four vertices of $P$ form a transitive tournament and $U$ consists of the other two, then (\ref{all}) says
$i(T[Q\cup U])\ge 23-0-20+6=9$, but $I(8)=8$.  Only one of the four extremal tournaments with six vertices contains no such
four vertices, so $T[P]$ is known.  The search described next excludes the four remaining pairs.
\end{example}

\section{The search}\label{search}

It remains to show that
\begin{equation}\label{three}
  I(14)\le 31,\qquad I(16)\le 41,\qquad I(18)\le 55 .
\end{equation}
To prove $I(2q)<t$, we show that there is no tournament $T$ with $2q$ vertices and a set $P$ of $q$ low vertices, with
complement $Q$, that satisfies (\ref{all}) for all $U\subseteq P$.  Up to isomorphism there are $456$, $6{,}880$ and
$191{,}536$ tournaments with $7$, $8$ and $9$ vertices.  We go through all pairs of isomorphism types for $T[P]$ and $T[Q]$ with
\[
  i(T[P])+i(T[Q])\ge t-\tbinom q2 .
\]
For each pair, the arcs between $P$ and $Q$ are chosen for one vertex of $P$ after the other.

\subsection*{One step}  Let $U\subset P$ be the set of the vertices placed so far, so that $T[Q\cup U]$ is known.  For every
$x\in P\sm U$ we keep the list $C(x)$ of all \emph{rows} that are still possible, where the row of $x$ is the set of the
vertices of $Q$ that beat it.  At the start, $C(x)$ consists of all sets of at most $h-\In_P(x)$ vertices of~$Q$, since $x$ is
low.  At the start and after each step every list is reduced: a row stays in $C(x)$ only if it gives $T[Q\cup U\cup\{x\}]$ at
least the index $\tau(U\cup\{x\})$, as (\ref{all}) demands.  If some list becomes empty, the search goes back.  Otherwise a
vertex with the shortest list is placed next, with each of its rows in turn.  Symmetries of $T[P]$ and $T[Q]$ are not used.

If $T$ satisfies (\ref{all}) for all $U$, its rows are never removed.  So every such $T$ is found.  Conversely, the last
step checks (\ref{all}) for $U=P$, so everything that is found has index at least~$t$.  On the way, (\ref{all}) is used only
for the sets $U\cup\{x\}$, about $q^2/2$ of the $2^q$ subsets of $P$, but these have every size.

\subsection*{Testing all rows at once}  Let $W=Q\cup U$ and $m=|W|$.  For all $J\subseteq W$ we need the index $g(J)$ of the
tournament that arises from $T[W]$ by adding a vertex $x$ that is beaten exactly by the vertices in~$J$; for $x\in P\sm U$ the
set $J$ consists of the row of $x$ and the vertices of $U$ that beat~$x$.  Consider the rankings in which $A$ is the set of the
vertices above~$x$.  With $f$ from (\ref{subsets}), the best of them has
\begin{equation}\label{insert}
  f(A)+f(W\sm A)+\Bigl(\sum_{y\in A}\In_W(y)-\tbinom{|A|}2\Bigr)+|A\bigtriangleup J|
\end{equation}
backward arcs.  The bracket counts the arcs from $W\sm A$ to $A$.  The last term belongs to $x$: it beats the vertices
of $A\sm J$ and is beaten by those of $J\sm A$.  So $g(J)$ is the minimum over $A$ of a function of $A$ plus the
distance $|A\bigtriangleup J|$.  Such a minimum can be taken one coordinate at a time: start with the first three terms
as a function $g$ on the subsets, and for each $v\in W$ replace $g(J)$ by
$\min\bigl(g(J),\,g(J\bigtriangleup\{v\})+1\bigr)$ for all~$J$.  This gives all $2^m$ values with about $m2^m$
operations.  When a vertex is placed, $f$ is known for half of the subsets already.

\subsection*{Results}  Table~\ref{runs} shows the searches with $t=I(n)+1$.  Nothing was found, which proves
(\ref{three}).

\begin{table}[ht]
\caption{The searches for tournaments with $n=2q$ vertices and index at least~$t$.  Partial tournaments consist of $T[Q]$ and
at least one placed vertex of~$P$; their number depends on the numbering of the vertices and on the choice among equally long
lists.  The time is processor time, summed over all cores.}\label{runs}
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$n$ & $t$ & types of halves & pairs $(T[P],T[Q])$ & partial tournaments & time\\
\midrule
 8 &  9 &      4 &        0 &             0 & $<0.1$ s\\
10 & 16 &     12 &        1 &             0 & $<0.1$ s\\
12 & 23 &     56 &       16 &            48 & $<0.1$ s\\
14 & 32 &    456 &   2{,}215 &   102{,}072 & 0.1 s\\
16 & 42 & 6{,}880 & 808{,}740 & 3{,}198{,}869{,}556 & 3.1 h\\
18 & 56 & 191{,}536 & 25{,}537{,}260 & 2{,}367{,}246{,}714 & 3.1 h\\
\bottomrule
\end{tabular}
\end{table}

The searches are short because the bounds in (\ref{all}) are close to the largest possible indices.  For $n=14$ and $t=32$, the
tournaments $T[Q\cup U]$ with $8,\dots,13$ vertices must have index at least $7$, $9$, $13$, $16$, $21$, $26$, while the maxima
are $8$, $12$, $15$, $20$, $22$, $28$.  Only $51{,}859$ of the $9{,}733{,}056$ tournaments with ten vertices have index
at least~$13$.

\section{Checks}\label{checks}

The main program is written in C++ (\texttt{halves.cpp}).  It generates the types of the halves itself; their numbers
agree with sequence A000568 of~\cite{OEISA000568}.  The following checks were made.

\emph{Known results.}  With $t=I(n)+1$ the program confirms the values for $n=6$, $8$, $10$, $12$, and with $t=I(n)$ it finds
$4$, $66$ and $1$ extremal tournaments for $n=6$, $8$, $10$, as in the
literature~\cite{Bermond1972,HardouinDuparc1975}.  For $n=10$ and $t=13$ it finds $51{,}859$ tournaments.  These are exactly
the tournaments of index at least $13$ in the list of all tournaments with ten vertices, which we generated with
nauty~\cite{McKayPiperno2014}.

\emph{A target that is reached.}  For $n=14$ and $t=31$ the search finds $56$ tournaments.  With halves of eight and nine
vertices the complete search was not made for such targets, but the pairs of halves of two known tournaments were tried: for
$D_2(Q_7)$ and $t=41$, and for $Q_{19}$ without a vertex and $t=55$, the program finds the given tournament again.

\emph{A second program.} The second program is written in Rust.  The session of the AI system that wrote it was given
Proposition~\ref{conditions}, the idea of testing all rows at once and the results to be confirmed, but no part of the first
program.  The second program fixes the number of defeats of every vertex of $P$ in advance and uses (\ref{all}) with the sum
of these numbers over $P\sm U$ in place of~$hk$; and it tests pairs of vertices of $P$ with a table made once for
each~$T[Q]$.  So the numbers of partial tournaments are different, but the pairs of halves and the results can be compared.
It finds the same $51{,}859$ tournaments for $n=10$ and the same $56$ for $n=14$, and none for the pairs $(n,t)$ in
Table~\ref{runs}; for $n=16$ and $n=18$ it went through $1{,}703{,}912{,}430$ and $886{,}760{,}824$ partial tournaments.
It, too, finds given tournaments of index $41$ and $55$ again from their pairs of halves.

\emph{The lists.}  The subtournaments that remain when one vertex is deleted from the $2$ and $12$ extremal tournaments with $13$
and $15$ vertices are, up to isomorphism, exactly the $10$ and $56$ extremal tournaments with $12$ and $14$ vertices, as
Lemma~\ref{oddeven}(c) demands.

\emph{How to repeat the checks.}  In~\cite{Repository}, \texttt{check\_examples.py} computes the indices in
Proposition~\ref{examples}, and \texttt{check14.py}, which needs only the standard library of Python, repeats the
search for $n=14$ in less than a minute; it also confirms by counting labelled copies that its list of the $456$ types is
complete.
The search with \texttt{halves.cpp} takes a tenth of a second for $n=14$, and a different proof for $n=14$, which adds one vertex
at a time to tournaments with ten vertices, takes about $25$ minutes of processor time (\texttt{layers14.cpp}).

\section{The formal proof for \texorpdfstring{$n\le15$}{n at most 15}}\label{lean}

The values for $n\le 15$ have also been proved in Lean~4~\cite{deMouraUllrich2021} with the library
Mathlib~\cite{Mathlib2020}.
These are the definitions and the statement from the file \texttt{lean/Challenge.lean} of the repository, without its comments;
$V$ stands for any type of vertices.
\begin{lstlisting}
structure Tournament (V : Type*) where
  Beats : V → V → Prop
  irrefl : ∀ x, ¬ Beats x x
  total : ∀ x y, x ≠ y → (Beats x y ↔ ¬ Beats y x)

def Tournament.IsTransitive (T : Tournament V) : Prop :=
  ∀ x y z, T.Beats x y → T.Beats y z → T.Beats x z

def Tournament.reversedArcs (T T' : Tournament V) : Set (V × V) :=
  {a | T.Beats a.1 a.2 ∧ T'.Beats a.2 a.1}

noncomputable def Tournament.slaterIndex (T : Tournament V) : ℕ :=
  sInf {k | ∃ T' : Tournament V, T'.IsTransitive ∧ (T.reversedArcs T').ncard = k}

theorem largest_slaterIndex (n : Fin 16) :
    IsGreatest {k | ∃ T : Tournament (Fin n), T.slaterIndex = k}
      (![0, 0, 0, 1, 1, 3, 4, 7, 8, 12, 15, 20, 22, 28, 31, 38] n)
\end{lstlisting}
The theorem says that for $n=0,\dots,15$ entry number $n$ of the list is the largest index of a tournament with $n$ vertices.

The search for $n=14$ is evaluated by the kernel of Lean itself; neither the programs of the other sections nor code produced
by the compiler of Lean is used.  The proof depends only on the three standard axioms \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.  It was also accepted by the four other proof checkers that are distributed with
Lean: Lean4Lean~\cite{Carneiro2024}, nanoda~\cite{Nanoda}, con-leche~\cite{ConLeche} and its port con-ron to
Rust~\cite{ConRon}, which has its own arithmetic for large numbers.  (The last two were themselves written by AI, con-leche by
Claude, under the supervision of J.~Breitner.)

The lists of the isomorphism types with at most seven vertices are proved to be complete: for every type with $k\le 6$ vertices
and each of its $2^k$ extensions by one vertex, $4055$ extensions in all, a stored permutation takes the extension to a member of
the next list.  Two devices keep the search small.  A table with one value for every subset of $m$ vertices is stored as a single
natural number with $2^m$ bytes, so that a step of the search consists of several hundred operations on large numbers, for which
the kernel uses fast arithmetic.  And the following case analysis replaces most of the search.

\begin{proposition}\label{short}
Suppose that $T$ has $14$ vertices and $i(T)\ge 32$.  Then any seven low vertices of $T$ form an extremal tournament.
Consequently $T$ has exactly seven low vertices, and $T[P]$ and $T[Q]$ are both extremal.
\end{proposition}

\begin{proof}
For the first statement the search has to exclude the pairs with $i(T[P])\le 6$ and $i(T[P])+i(T[Q])\ge 11$.  There are
$1749$ of them, and the version of the search used in Lean ends after about $7400$ partial tournaments without a result.  It
places the vertices of $P$ in a fixed order, and instead of $f$ it uses the number of backward arcs of some ranking of each
subset; such upper bounds for $f$ are enough to exclude a pair.

The two extremal tournaments with seven vertices are regular.  Suppose there were a set $X$ of eight low vertices.  Then
$T[X\sm\{z\}]$ is regular for every $z\in X$, so every other vertex $x\in X$ beats exactly three vertices of $X\sm\{z\}$.
Hence $x$ beats four vertices of $X$ if it beats $z$, and three if it does not.  As $z$ was arbitrary, $x$ beats all or none of
the seven other vertices of~$X$, a contradiction.

So $T$ has at most seven low vertices.  The same holds for the reversed tournament, which has the same index.  As every vertex
is low in exactly one of the two, each of them has exactly seven, and the first statement applies to both.
\end{proof}

Four pairs of halves remain, and the search excludes them after about $12{,}500$ partial tournaments.

\section{Extremal tournaments and larger \texorpdfstring{$n$}{n}}\label{larger}

\begin{proof}[Proof of Theorem~\ref{extremal}]
For even $n\ge 6$ the search with $t=I(n)$ finds every extremal tournament or its reverse.  For odd $n\ge 5$ the extremal
tournaments are the tournaments $S^+$ of Lemma~\ref{oddeven}(c).  A tournament with $n=3$ or $n=4$ is extremal if and only if it
contains the cyclic triangle, and there are $1$ and $3$ such tournaments.
\end{proof}

\begin{table}[ht]
\caption{The extremal tournaments up to isomorphism: their number, the scores that occur \textup{(}the score of a vertex is the
number of vertices it beats\textup{)}, and the orders of the automorphism groups \textup{(}exponents are
multiplicities\textup{)}.}\label{list}
\small
\begin{tabular}{@{}rrrll@{}}
\toprule
$n$ & $I(n)$ & number & scores & group orders\\
\midrule
 8 &  8 & 66 & $3,4$ ($44$ of them); \ $2,3,4$ ($11$); \ $3,4,5$ ($11$) & $1^{59}\;3^{6}\;9$\\
 9 & 12 &  8 & $4$ & $1^3\;3^4\;81$\\
10 & 15 &  1 & $4,5$ & $5$\\
11 & 20 &  1 & $5$ & $55$\\
12 & 22 & 10 & $5,6$ & $1^8\;3^2$\\
13 & 28 &  2 & $6$ & $3^2$\\
14 & 31 & 56 & $6,7$ & $1^{32}\;3^{20}\;7^2\;21^2$\\
15 & 38 & 12 & $7$ & $3^6\;7^2\;9^2\;21^2$\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{list} describes the extremal tournaments; the lists for $3\le n\le 15$ are part of~\cite{Repository}.  For $n=14$
the search with $t=31$ runs through $26{,}401{,}096$ partial tournaments in a minute.  Both doubly regular tournaments with $15$
vertices are extremal, and $D_1(Q_7)$ is one of them.
Of the two with $19$ vertices~\cite{McKayDigraphs} only $Q_{19}$ is extremal; the other one has index~$63$.

\subsection*{Upper bounds for larger \texorpdfstring{$n$}{n}}  Let $h=\lfloor (n-1)/2\rfloor$ and $q=\lceil n/2\rceil$, and call a
vertex \emph{low} again if at most $h$ vertices beat it.  A tournament $T$ with $n$ vertices or its reverse has at least $q$ low
vertices.  Let $P$ be a set of low vertices of~$T$.  If $i(T)\ge t$, then by Lemma~\ref{split}
\begin{equation}\label{need}
  i(T[X])\ \ge\ t-I(n-k)-hk+\tbinom k2 \qquad\text{for all } X\subseteq P,\ k=|X|.
\end{equation}
So $I(n)<t$ if no tournament with $q$ vertices has this property, and here an upper bound may take the place of $I(n-k)$.
We build the tournaments with property (\ref{need}) vertex by vertex, up to isomorphism.  For $n=24$ and $t=108$, for
example, there are $45$, $211$, $663$, $621$, $10$, $1$ and $0$ of them with $6,\dots,12$ vertices, so $I(24)\le 107$.
For $n=22$ and $t=89$ only $Q_{11}$ has the property among the tournaments with eleven vertices, and none with twelve.  So $T$
has at most eleven low vertices.  The same holds for the reversed tournament, and as every vertex is low in exactly one of the
two, each of them has exactly eleven.  Hence $T[P]$ and the reverse of $T[Q]$ are isomorphic to $Q_{11}$, which is isomorphic to
its own reverse.  The search of Section~\ref{search} excludes this pair of halves, so $I(22)\le 88$.
With Lemma~\ref{oddeven}(a) for odd~$n$, this gives the upper bounds in Table~\ref{large} (command \texttt{halves bounds}, about
a minute, and again \texttt{check\_bounds.py}).
The inequalities used before are of the same kind: Jung~\cite{Jung1970} takes one~$k$ and $i(T[X])\le I(k)$;
Bermond~\cite{Bermond1972} uses that every tournament with eight vertices contains a transitive one with four (Stearns,
see~\cite{ErdosMoser1964}); Hardouin Duparc~\cite{HardouinDuparc1975} that every tournament with ten vertices contains eight
that span index at most~$7$.

\begin{table}[ht]
\caption{Bounds for $I(n)$, $20\le n\le 31$, and the upper bounds in the table of~\cite{CharonHudry2010}.  Bold numbers are
new.}\label{large}
\small\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lcccccccccccc@{}}
\toprule
$n$ & 20 & 21 & 22 & 23 & 24 & 25 & 26 & 27 & 28 & 29 & 30 & 31\\
\midrule
lower bound & 67 & 77 & \textbf{84} & \textbf{95} & 100 & 112 & 122 & 135 & 140 & 154 & 165 & 180\\
upper bound & \textbf{71} & \textbf{81} & \textbf{88} & \textbf{99} & \textbf{107} & \textbf{119} & \textbf{128} &
\textbf{141} & \textbf{152} & \textbf{166} & \textbf{177} & \textbf{192}\\
before & 73 & 83 & 91 & 102 & 110 & 122 & 137 & 150 & 161 & 174 & 181 & 196\\
\bottomrule
\end{tabular}
\end{table}

For $n=26$ and $n=28$, Jung's inequality with the values and bounds known before already gives $132$ and~$155$, and hence, by
Lemma~\ref{oddeven}(a), $145$ and $169$ for $n=27$ and $n=29$.
The lower bounds for $n=20$, $21$, $24$, $25$, $28$ and $29$ were first reached by Gunananthan~\cite{Gunananthan2026}; those
for $n=22$ and $n=23$ are from Table~\ref{doubled}.  For $n=27$ and $n=31$ they are the indices of $Q_{27}$ (over the field
with $27$ elements) and $Q_{31}$, from which one vertex is deleted for $n=26$ and $n=30$; these four values are in the table
of~\cite{CharonHudry2010}.

The doubling $D_0$ also works for a nearly regular tournament $R$ if $x$ beats $x'$ for those $x$ that beat fewer vertices of
$R$ than the others.  For the extremal tournament $R$ with ten vertices, $D_0(R)$ is again nearly regular and has index~$67$,
and $D_0(R)^+$ has index~$77$, the best values known for $n=20$ and $n=21$.

The first open value is $I(20)$.  To prove $I(20)\le 70$ with our method we would have to search $3.2\cdot 10^{9}$ pairs of
tournaments with ten vertices, $127$ times as many as for $n=18$, and to decide whether $I(20)=67$ we would have to search
$1.8\cdot 10^{12}$.

\section*{Authorship and use of AI}

The author chose the problem, directed the work and reviewed the paper, and takes full responsibility for its content.
Under this direction, the AI system Claude developed the arguments, programs and formal proof, searched the literature and
drafted the text.  The programs, data and formal proof are public~\cite{Repository}, so that the results can be checked
independently.

\bibliographystyle{plainurl}
\bibliography{references}

\end{document}